\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.92in,top=0.99in,bottom=0.94in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,titlesec,hyperref}
\definecolor{ink}{HTML}{152E43}
\definecolor{accent}{HTML}{006962}
\definecolor{muted}{HTML}{465C6B}
\definecolor{tint}{HTML}{EAF4F3}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,pdftitle={An integral marking at the order-seven fibre},pdfauthor={J. Vincent Santini}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{accent}}{}{0em}{}
\titlespacing*{\section}{0pt}{0pt}{9pt}\titlespacing*{\subsection}{0pt}{8pt}{2pt}
\newcommand{\QQ}{\mathbb Q}\newcommand{\ZZ}{\mathbb Z}\newcommand{\CC}{\mathbb C}

\newcommand{\spc}{\operatorname{sp}}\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Zy}{Z_Y}\newcommand{\Ry}{R_Y}
\newcommand{\boxtext}[1]{\par\smallskip\noindent\begingroup\setlength{\fboxsep}{10pt}\colorbox{tint}{\parbox{\dimexpr\linewidth-20pt\relax}{#1}}\par\endgroup\smallskip}
\newcommand{\step}[1]{\textbf{\color{accent}#1}\enspace}
\newcommand{\file}[1]{\texttt{\small #1}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\title{An integral marking at the order-seven fibre}
\author{J. Vincent Santini}
\date{29 December 2026}
\begin{document}
{\sffamily\color{accent}\bfseries SPECIALIZATION\quad / \quad PREPRINT CANDIDATE\hfill 29 DECEMBER 2026}\par
\vspace{8pt}
{\fontsize{24}{28}\selectfont\bfseries\color{ink}An integral marking\\at the order-seven fibre\par}
{\large\color{muted}The two exceptional classes, their odd projections and their integral lifts\par}
\vspace{4pt}
\textbf{J. Vincent Santini}\quad\textit{Created with the help of my AI assistant.}

\begin{abstract}
We compute an integral Betti marking at the order-seven fibre of the conductor-seven Mumford family. Each of the two marked odd directions has a unique trace-free flat lift with a nonzero even component. The odd projection of the integral trace-free lattice has index three in the integral odd plane. Allowing divisor products makes the projection surjective. We establish algebraicity of both lifts on the special fibre. Our argument does not extend this result to smooth fibres.
\end{abstract}

Let $A_t=\Jac(C_{7,t})$ be the Bouchet--Hanselman--Pieper--Schiavone family over $S=\mathbb P^1_{\CC}\setminus\{0,1,\infty\}$. Use the compact-type limit after $t=1+s^7$, approaching on $s>0$. Write $A=E\times J_D$ for the limit. We work in
\[
 \mathcal T_t=H^2(A_t,\QQ)\otimes H^2(A_t,\QQ)\ \subset H^4(A_t^2,\QQ).
\]
Here $(2,2)$ in the copy grading means degree two on each factor. The Hodge bidegree is a separate grading. Odd and even always refer to the involution negating the elliptic factor simultaneously in both copies at the limit.

\subsection{Theorem and scope}
In the primitive endomorphism convention of \S4, let $\Pi_-$ be the trace-free part of the very general Hodge commutant. Put $\mathcal F=\spc(\Pi_-)$. The following conclusions use the explicit integral marking of \S\S1--3 and the finite certificates in the accompanying archive.

\textbf{1.} The finite-orbit space of $\mathcal T$ has dimension four. Two dimensions are generic divisor products and two constitute $\mathcal F$. Both parity projections of $\mathcal F$ have rank two. In fact the entire twelve-dimensional odd CM Hodge subspace in this copy grading has zero intersection with the space of classes with finite monodromy orbit.

\textbf{2.} The period-one representatives $R_0,\Ry$ in \S6 span the odd projection. Their unique lifts $Z_0,\Zy$ have 36 even and 12 odd entries each. The odd projection of the integral trace-free lattice has index three in the integral odd plane. The integral invariant lattice maps onto that odd lattice once divisor terms are allowed.

\textbf{3.} The two full classes admit algebraic representatives on $A^2$ and an algebraic correspondence from $A$ realizes both at the level of cohomology. Appendix F gives two transfers from Fermat products.

\textbf{4.} With all three copies moving, the class of the correspondence in \S10 cannot remain Hodge at any smooth parameter, including $t=2$ (Appendix E).

\step{Status.} AI-assisted preprint candidate, based on version 2. The historical eigenvector scales remain undocumented. The geometric identifications require independent specialist review. The algebraicity argument here applies only to the special fibre.
\newpage
\section{The family and the path of the branch points}
For reproducibility the defining equation in [1, (4.6)] is $64y^2=tF(x,t)$, where
\[
\begin{aligned}
F={}&(64t-108)x^{10}-567x^9-3024tx^8-(5376t^2+3024t)x^7\\
&-12096t^2x^6-6048t^2x^5+5376t^3x^4+6912t^3x^3-1792t^4x .
\end{aligned}
\]
Put $u=1+2/x$, $Y=(u-1)^5y$, and $G_t(u)=(u-1)^{10}F(2/(u-1),t)/64$. Then $Y^2=tG_t(u)$ has nine finite roots and one branch point at infinity. Its leading coefficient is $-56t^5$. The discriminant of $G_t$ is a nonzero constant times $t^{28}(t-1)^{12}$. The chart therefore works even across the degree drop at $27/16$ in $x$.

The outer and inner limits, respectively, are
\[
 \begin{aligned}
 v^2&=-56u^3+504u^2-1152u,\quad &&v=Y/u^3,\\
 Z^2&=3456-1152X^7,\quad &&X=u/s^2,\quad Z=Y/s^7.
 \end{aligned}
\]
Indeed $G_1$ is $u^6$ times the outer cubic and $s^{-14}G_{1+s^7}(s^2X)$ is polynomial with the displayed constant term in $s$. The components meet at $u=0$ and $X=\infty$. This is the compact-type reduction of [1, Lemma 4.9]. The separating circle contributes no $H_1$. Pinching it identifies the integral homology with the orthogonal direct sum of the homologies of the two components, by cutting the oriented surface along the circle and capping both boundaries.

\subsection{A certified route from the smooth fibre}
Order finite roots by $\Re((5+i)u)$ at $t=2$. The connector runs along the real axis to $t=1+2^{-56}$. For a positive meridian of zero, follow $2,2+i,1/2+i,1/2$, traverse the diamond about zero through $i/2,-1/2,-i/2,1/2$ and return by the reverse stem. For one, go to $3/2$, use the diamond $3/2,1+i/2,1/2,1-i/2,3/2$, and return. These are a geometric generating pair of the twice punctured affine line. The stems can be separated near the base point and the diamonds shrunk to small circles.

\begin{center}
\begin{tabular}{lrrr}\toprule
Path & Certified segments & Braid letters & Sheet sign on return\\\midrule
Real connector & 695 & 0 & ---\\
Meridian of zero & 1,834 & 58 & $-1$\\
Meridian of one & 718 & 12 & $+1$\\\bottomrule
\end{tabular}
\end{center}

The letters describe a homotopic polygon of centres. A word of length zero needs no claim that the exact projected paths have no cancelling crossings. For the monic equation the sheet at a distant marked point is continued without a twist. Restoring $-56t^5$ contributes the square-root winding sign. Omitting it changes the action on $H_1$.

\newpage
\section{The eight limiting cycles}
Use $\zeta=\exp(2\pi i/7)$, $r=3^{1/7}$ and $g=i\sqrt7$. On the inner curve let $C_m$ run from $r\zeta^m$ through zero to $r\zeta^{m+1}$ on the sheet $Z(0)>0$, returning on the opposite sheet. Put $c_j=C_{3+j}$ with subscripts modulo seven. On the outer curve let $\gamma$ run from $0$ to $+\infty$ with $v$ negative imaginary and back on the other sheet. Let $\lambda$ lift the negative axis, oriented so that its period divided by the period on $\gamma$ is positive imaginary. Set $\eta=(\gamma+\lambda)/2$.

\step{Outer orientation.} The two axis loops meet at both branch endpoints. Their nonparallel periods make the total intersection nonzero, hence $\gamma\cdot\lambda=2$ by the complex orientation. Let $b$ lift the segment from zero to the upper nonreal outer root, on the sheet obtained by moving slightly above the positive axis. Its only intersection with either axis is at zero. In a square-root coordinate the outgoing tangent rotates by half the argument, giving $\gamma\cdot b=b\cdot\lambda=1$. Thus $b=\eta$ and $(\eta,\lambda)$ is a positive integral basis. The vertical arc joining the two nonreal roots misses the negative axis. Its lift, oriented to pair to $+1$ after $b$, is $\lambda$.

\step{Inner orientation.} The $C_m$ deform to the corresponding polygon edges. Consecutive edges pair to $+1$ by the square-root coordinate at the shared root, and all other distinct non-neighbours are disjoint. For example in $Z$ the incoming tangent is the negative of the square root on the preceding chord and the outgoing one is the root on the next chord, both continued from $Z(0)>0$. Their ordered determinant is positive. Six consecutive edges have alternating chain matrix of determinant one. The sum of all seven is zero by pairing with this basis. If $R$ runs out from $r$ to infinity with $Z$ negative imaginary and returns, $R\cdot C_0=1$ and $R\cdot C_6=-1$, with all other pairings zero. Consequently $R=-c_0-c_2-c_5$.

\step{The joining arc.} At the limit the seven inner labels in projected order are $3,4,2,5,1,6,0$, followed by the upper and lower outer roots. The seventh arc lifts to $R+\eta$. To see the relative sign, bend its initial part onto the positive real ray, then to the upper outer root. This deformation takes place to the right of the other cluster points. On the intervening real segment the ordinate is negative imaginary on the outgoing sheet. Both $Y/s^7$ and $Y/u^3$ divide by positive numbers there. Appendix B proves the local sign with explicit bounds.

\step{The first six arcs.} A chord in the heptagon can be drawn through the centre with the sheet fixed there. Its lift from label $a$ to $b$ is the cyclic sum $C_a+\cdots+C_{b-1}$ by cancelling the repeated radial segments. For the six consecutive pairs in the projected order the signs are $+,+,-,-,+,+$, determined backwards by the intersection with $R$ and by the adjacent pairing $+1$. The explicit radial basis and the signed elliptic dual in the earlier convention are given in Appendix A.

\step{Arc check.} For the last inner chord $C_6$ the tangent arriving at $r$ is negative real in $Z$ and the outgoing tangent of $R$ is negative imaginary, giving $C_6\cdot R=1$. The nonconsecutive chords are disjoint in their projected strips. Hence the signs determined by the adjacent intersections make the whole chain coherent. This fixes the relative sign of the two components without using a period fit.

\newpage
\section{Two integral comparison matrices}
Let $J_n$ denote the alternating chain matrix with superdiagonal $1$. For nine finite branch points the eight lifted consecutive arcs have matrix $J_8$ and are a basis since $\det J_8=1$. In the target basis $(\eta,\lambda,c_0,\ldots,c_5)$ put $J=\diag(J_2,J_6)$. With column vectors the comparison from the $u$ chain is
\[
 B=\begin{pmatrix}
0&0&0&0&0&0&1&0\\0&0&0&0&0&0&0&1\\
1&0&0&0&0&0&-1&0\\0&1&0&0&0&0&0&0\\
0&1&1&-1&0&0&-1&0\\0&1&1&-1&-1&1&0&0\\
0&1&1&-1&-1&0&0&0\\0&1&1&0&0&0&-1&0
 \end{pmatrix},\quad B^tJB=J_8,\quad \det B=1.
\]
The original \emph{Mumford Powers} chain orders $x$ by $\Re((10000+3244i)x)$. Its first eight arcs give the following comparison to the same target, up to the common sheet choice.
\[
 F_{\!x}=\begin{pmatrix}
0&0&0&0&0&0&1&0\\0&0&0&0&0&-1&0&1\\
0&0&0&-1&-1&1&0&0\\0&-1&1&1&-1&0&0&0\\
0&-1&0&0&-1&1&0&0\\1&-1&0&0&-1&0&0&0\\
1&-1&0&0&-1&1&0&0\\0&0&0&0&-1&0&0&0
 \end{pmatrix},\qquad F_{\!x}^{t}JF_{\!x}=J_8 .
\]
For $0\le h\le1$ move the sphere by
\[
 u\longmapsto\frac{q_0(1-h)+qh(u-1)}{(1-h)(u-1)+2h},
 \qquad q_0=2500+811i,\quad q=2500+500i .
\]
Its determinant never vanishes since $q_0/q$ is nonreal. The endpoints are positive rescalings of the original projection and a translate of the final one. The marked point $u=\infty$ moves to infinity on the right. The first eight final arcs have a finite limit. The ninth in a ten-point chain equals minus the sum of arcs 1, 3, 5, 7 by intersection with the first eight.

The signed word for this isotopy has 70 letters. A positive letter moves the right root above its neighbour. The lifted twist on homology is $I+vv^tJ_8$ for the associated arc $v$ by the local double cover of a two-point disk. Equivalently the positive braid sends upper meridians $(a,b)$ to $(aba^{-1},a)$, which on the neighbouring core classes adds $-v$ on the left and $+v$ on the right. Later letters multiply on the left. The archive checks both conjugacies $F_{\!x}M_j^x=L_jF_{\!x}$, $j=0,1$, against the archived words. On ordinary dual cohomology use $F_{\!x}^{-t}$. For the Poincar\'e-dual chain convention of the manuscript use $JF_{\!x}$ up to common sign.

\newpage
\section{Monodromy, finite orbits and the Hodge plane}
Write $D$ for the automorphism induced by $X\mapsto\zeta X$ on the inner component, extended by the identity on $E$. In the marked basis, $L_1=D_*^2$ since $D_*c_j=c_{j+1}$, $c_6=-\sum_{j=0}^5c_j$. This is also the result of following $s$ to $\zeta s$. The word calculation gives
\[
 L_0=\begin{pmatrix}
0&0&-1&0&0&0&0&1\\-1&0&0&0&0&0&0&-1\\
1&1&1&0&0&0&0&-1\\0&1&0&0&0&-1&1&0\\
1&1&1&0&0&-1&0&0\\0&1&0&0&1&0&0&-1\\
1&1&0&-1&1&0&0&0\\0&1&1&0&0&0&0&-1
 \end{pmatrix},\qquad L_\infty=(L_1L_0)^{-1}.
\]
The matrices are symplectic, $L_0^2=-I$, $L_1^7=L_\infty^3=I$. The inverse product specifies our path convention at infinity. In the dual basis let $C=-J^{-1}$, $G=\bigwedge^2 C$, $p=(J_{ij})_{i<j}$, $c=(C_{ij})_{i<j}$. Then $Gp=c$, $c^tp=4$, and $P=pc^t/4$ is the polarization projector. A tensor $T$ is a $28$ by $28$ matrix with action $T\mapsto g_jTg_j^t$, $g_j=\bigwedge^2 L_j^{-t}$. Since $g_j^tGg_j=G$, it corresponds to $TG$ (Appendix C). The trace-free primitive conditions are $PTG=TGP=0$, $\tr(TG)=0$.

\subsection{Why a finite cover cannot add a missing lift}
Set $H=(L_0 L_1 L_0 L_1^5)^{13}$, $H'=L_1HL_1^{-1}$. Both are identity modulo 3. If a rational tensor has finite orbit, either element acts with finite order on the saturated lattice of the rational span of its orbit. Congruence modulo 3 restricts to this lattice by saturation. A finite-order integral matrix congruent to identity modulo 3 is identity. Indeed, take a nonidentity power of prime order $\ell$ and write it as $I+3^aB$, $a\ge1$, with $B$ nonzero modulo 3. The binomial expansion of its $\ell$th power has first nonzero term of valuation $a$ for $\ell\ne3$ and $a+1$ for $\ell=3$, impossible.

On the exterior square the two elements together have a commutant of dimension at most four. Here is the small certificate in \file{finite.py}. Reduce modulo 101. Starting with the first vector $v$, append independent word images under the two generators in breadth-first order. The resulting basis matrix $U=(W_jv)$ has determinant $100$ modulo 101. A commuting operator $A$ is determined by $w=Av$ since $A W_jv=W_jw$. For each generator $g$ the relations
\[
 \left(gW_j-\sum_i (U^{-1}gU)_{ij}W_i\right)w=0
\]
already have rank 24 through zero-based column 14 of the first generator. This bounds the modular commutant by four, hence the rational one by four. The linear system on all operator entries has integral coefficients, so reduction cannot increase its rank.
\newpage
\section{Identifying the two marked lifts}
The exact rational calculation in \file{fixed.py} uses the same cyclic-vector method for $g_0,g_1$. The four commuting matrices are spanned by $I,P,A_*,B_*$, with the last two primitive and trace-free. They satisfy
\[
 A_*^3=7(A_*+I-P),\qquad B_*=6A_*^2-9A_*-28(I-P).
\]
The first polynomial on the primitive part is Eisenstein at seven. Its discriminant is $49$. A root is $\nu^2-\nu-2$ for $\nu=2\cos(2\pi/7)$ by $\nu^3+\nu^2-2\nu-1=0$. Direct multiplication proves independence and commutation. The upper bound in \S4 proves that the finite-orbit space is exactly this fixed space. In particular the commutant is the product of $\QQ$ and a cubic field. The invariant tensors $G^{-1},pp^t$ are divisor products up to rational scalars, as follows from the square of the cross polarization and the two factor polarizations.

\step{Hodge justification.} Apply the global invariant cycle theorem [2, Thm.~33] to the smooth projective family of squares and project to copy degree $(2,2)$. The invariant space is a Hodge substructure, being the image of cohomology of a smooth projective compactification followed by a Hodge projector. Using the polarization to identify this block, after twist, with endomorphisms makes the Hodge circle act on the invariant algebra by algebra automorphisms. The complex algebra is a product of four copies of $\CC$, so its automorphism group is finite. The connected circle acts trivially. Every invariant here is therefore Hodge.

Conversely, on the universal cover each rational flat tensor has either a discrete Hodge locus or is Hodge everywhere, by the holomorphic Hodge filtration. Outside countably many points all rational Hodge tensors remain Hodge on continuation. Their monodromy orbit is finite by the positive definite restriction of a flat polarization to the real Hodge classes of type $(0,0)$ and the fixed integral denominator. This proves the very general assertion. The same argument for endomorphisms of $H^1$ gives only scalars, as the two matrices of \S4 have scalar common centralizer on $H^1$ (checked in the certificate). Thus the generic divisor classes on the square are generated by the polarizations and the cross class. Their products give just the two stated directions in this copy grading.

\subsection{The period-one vectors}
Let $e=(H_E,\overline H_E,h_1,\ldots,h_6)$ be the eight cohomology columns given by
\[
 H_E(\eta)=(1+g/7)/2,\quad H_E(\lambda)=g/7,\qquad h_j(c_k)=\zeta^{jk},
\]
with zero entries on opposite factors. They form an invertible matrix $V$ in the integral dual basis. The holomorphic indices are $0,2,3,4$. On $D$ this follows by integrating $X^{j-1}dX/Z$ for $j=1,2,3$, or by the one-dimensional deck eigenspaces. The next page verifies the elliptic normalization without numerical periods.

\newpage
\section{The elliptic normalization and the odd graph}
In $u=2x+3$, $v=\sqrt{-448}\,y$ the elliptic equation is $y^2=x^3-45x/28+27/28$. Set $\alpha=3/4+3g/28$, $b=3\alpha^2-45/28$, $\ell=(1-g)/2$. The morphism given on the affine open by
\[
 (x,y)\longmapsto
 \left((x+b/(x-\alpha))/\ell^2,\ y(1-b/(x-\alpha)^2)/\ell^3\right)
\]
fixes infinity and pulls the holomorphic differential back by $\ell$, by direct substitution. Thus twice this endomorphism minus the identity acts by $-g$. The two real axes in \S2 have pure imaginary and real periods for $du/(2v)$. Their lifts are primitive. The integral CM operator exchanges their lines and its square is $-7$. Its two integer multipliers have absolute values 1 and 7. The positive axis has the longer period since the denominator squared in absolute value for $u>0$ is proportional to $u(u^2-9u+144/7)$, smaller than the corresponding expression with $+9u$. Hence $H_E(\lambda)/H_E(\gamma)=g/7$, with the sign fixed by orientation. We normalize $H_E(\gamma)=1$.

\subsection{Recovery of the marked odd classes}
Put $U=e_1e_2e_3e_5$, $V'=e_0e_4e_6e_7$ with exterior products and
\[
 W=(U-V')/7,\qquad M=\pi_{2,2}m^*W,\qquad
 R=(D\times1)^*+(D^{-1}\times1)^*,
\]
where $m$ is addition. The two rational operators of the project record give
\[
 R_0=-\tfrac12(1+3R)M,\qquad \Ry=\tfrac1{14}(4R^2+5R-5)M.
\]
Here these equations \emph{define} the period-one representatives. Coefficient Galois multiplies deck labels and exchanges elliptic labels at nonsquares, with exterior signs. The ordered wedge $U$ is fixed by square units and complex conjugation takes it to $-V'$. Thus $W$ is rational and of type $(2,2)$.

With $N=\bigwedge^2\diag(-1,-1,1,1,1,1,1,1)$ write $o(T)=(T-NTN)/2$. Set $T_1=A_*G^{-1}$, $T_2=B_*G^{-1}$. The exact comparison is
\[
 \boxed{\quad (Z_0,\Zy)=(T_1,T_2)
 \begin{pmatrix}-1/2&-1/14\\1/2&-5/42\end{pmatrix},
 \qquad o(Z_0)=R_0,\quad o(\Zy)=\Ry .\quad}
\]
For the calculation use $\bigwedge^2(V^{-1})\,T\,\bigwedge^2(V^{-1})^t$. In each four-element list choose two entries for the first factor, insert the shuffle sign and apply the polynomial in $\zeta^a+\zeta^{-a}$ for their deck-weight sum $a$. Both columns agree in every slot over $\QQ[\zeta]$. The rational basis here is fixed by the row reduction in \file{fixed.py} and stored in \file{fixed.json}.

\newpage
\section{What the comparison decides}
Index lines from zero, shifting by eight on the second factor. In the plus block order the tuples as
\[
 (0,4,14,15),\ (0,6,12,15),\ (0,7,12,14),\
 (4,6,8,15),\ (4,7,8,14),\ (6,7,8,12)
\]
and in the minus block as
\[
 (1,2,11,13),\ (1,3,10,13),\ (1,5,10,11),\
 (2,3,9,13),\ (2,5,9,11),\ (3,5,9,10).
\]
The row spaces on both sides have the same reduced basis $Q$. With row coordinates the odd plane consists of $(aQ,a\Phi Q)$, $a\in\QQ(\zeta)^2$, where
\[
 Q=\begin{pmatrix}1&0&-1&-1&0&1\\0&1&1&1&1&0\end{pmatrix},
 \qquad \Phi=\begin{pmatrix}1&0\\-1&-1\end{pmatrix}.
\]
This follows directly from the signed shuffle formula since the three distinct sector values sum to zero. The matrix uses the row-vector convention. In column-vector convention transpose it. The agreement with the formal graph holds in the specified period-one coordinates.

\step{Why the pure residual cannot persist.} Among all $28^2$ positions, precisely 52 have Hodge type $(2,2)$ under every coefficient conjugation, by counting two holomorphic labels for each of the six units. Exactly 12 have odd elliptic count. The signed Galois action permutes lines, so those 12 slots give the complexification of the rational odd Hodge space. A rational basis is obtained from the first six successive first-factor deck translates of $M$ and of its elliptic CM transform, a rank-12 test. For each of $g_0,g_\infty$ the map $T\mapsto (1-o)(g_jTg_j^t)$ on this space has rank 12. Thus a restriction to the odd space as a $12$ by $12$ action would discard essential components. Appendix D proves this using just five cycles. By \S4 all finite-orbit classes here are fixed.

\step{A numerical identity with an exact meaning.} For the pairing $\langle T,S\rangle=\tr(TGS^tG)$ the two Gram matrices are
\[
 \operatorname{Gram}(Z_0,\Zy)=\begin{pmatrix}126&-18\\-18&6\end{pmatrix},\qquad
 \operatorname{Gram}(R_0,\Ry)=\begin{pmatrix}42&-6\\-6&2\end{pmatrix}.
\]
Parity is orthogonal. The even Gram is twice the odd Gram. The orthogonal projection of $o(Z)$ onto the fixed space is exactly $Z/3$ for $Z\in\mathcal F$, since the other two fixed directions are even and orthogonal to $\mathcal F$.

\boxtext{\textbf{Correction to F156c, \S1.} Orthogonality to specialized generic divisor products does not imply orthogonality to all special divisor products. The even correction lies in the additional directions. For any pure odd residual plane $P_{\rm res}$ one has $\mathcal F\cap P_{\rm res}=0$. Equality after odd projection is a different test.}

\newpage
\section{Integral lifting and the manuscript tensors}
All statements of integrality here concern Betti cohomology in the copy-degree $(2,2)$ K\"unneth summand. They do not assert integral algebraic cycles. Given an ordered tuple of rational tensors $S_j$, its coefficient lattice consists of all $a$ for which $\sum_j a_j S_j$ has integer entries in the dual integral basis. Form the matrix $T$ of vectorized columns and clear denominators by $q$. If the columns of $H$ form a basis of the image of $(qT)^t$ on the integral lattice, the answer is $qH^{-t}\ZZ^n$. This duality calculation is implemented by Hermite normal form in \file{divisors.py}.

For the ordered odd pair, the full trace-free pair and the even pair respectively, the generator matrices with basis vectors as columns are
\[
 B_o=\begin{pmatrix}7/2&0\\-21/2&14\end{pmatrix},\qquad
 B_f=B_e=\begin{pmatrix}7/2&0\\-21/2&42\end{pmatrix}.
\]
In particular an integral odd vector with coefficients $B_o(a,b)^t$ admits a trace-free integral lift if and only if $3\mid b$. For the entire four-dimensional space in order $Z_0,\Zy,G^{-1},pp^t$ the generator matrix is
\[
 B_{\rm all}=
 \begin{pmatrix}
 7/2&0&0&0\\-21/2&14&0&0\\0&-2/3&1&0\\0&-1/3&0&1
 \end{pmatrix}.
\]
The projection onto the odd lattice is now surjective. One can use the first two integral generators
\[
 U_1=\tfrac72(Z_0-3\Zy),\qquad
 U_2=14\Zy-\tfrac23G^{-1}-\tfrac13pp^t.
\]
The second gives a concrete example. The rational trace-free lift $14\Zy$ has denominator three. The two divisor terms remove it without changing its odd projection. The remaining two columns show that the generic divisor-product span meets this integral lattice in $\ZZ G^{-1}+\ZZ pp^t$.

\subsection{Comparison with the two existing witnesses}
Let $\beta_1,\beta_2$ denote the arrays stored in the \emph{Mumford Powers} v10 witness. Write $Q_x=\bigwedge^2(JF_{\!x})$. Entry by entry the comparison gives
\[
 (Q_x\beta_1Q_x^t,Q_x\beta_2Q_x^t)
 =(U_1,U_2,G^{-1},pp^t)
 \begin{pmatrix}1&-1\\2&-1\\0&8\\1&-2\end{pmatrix}.
\]
The determinant of the top block is one. Thus the witnesses give a basis of the integral invariant quotient by its saturated divisor part. The program also rechecks the manuscript's detector $1568$ for each witness and their sum. Specifically set $d=2T(cc^t-G)(I-P)$ in target coordinates. The number is $(27\tr(d^2)-\tr(d)^2)/81$. This comparison is additional to the proof of the marking, which did not use either witness to fit a matrix.
\newpage
\section{Algebraic realization at the CM fibre}
\step{Existence.} Shioda [3, Thm.~IV] proves the rational Hodge conjecture for arbitrary products of Fermat varieties of the same prime degree. Take the degree-seven Fermat curve $F_7$ given on an affine chart by $x^7+y^7=1$. The maps $a=x^7$, $w=xy^b$, for $b=1,2$, give finite maps to the smooth models of
\[
 D_b:\quad w^7=a(1-a)^b .
\]
Both have genus three by the three totally ramified points. For $b=1$, $(2a-1)^2=1-4w^7$ identifies the curve with the inner component after scaling. For $b=2$ the forms $da/w^3,(1-a)da/w^5,(1-a)da/w^6$ are holomorphic. Indeed the orders of $w$ at the points over $0,1,\infty$ are $1,2,-3$ and those of $da$ are $6,6,-8$. The forms have distinct characters $4,2,1$. Thus the $\QQ(\zeta)$ action on $H^1(D_2)$ restricts to the quadratic subfield $\QQ(g)$ with a single embedding on all holomorphic forms. The resulting rational Hodge structure is three copies of $H^1(E)$, choosing the conjugate embedding if necessary. A rational Hodge isomorphism on $H^1$ gives an isogeny by clearing denominators on the complex tori. Hence $\Jac(D_2)\sim E^3$.

Pullback and norm for the two finite maps make $A$ a quotient of a power of $\Jac(F_7)$. The Abel sum $F_7^{15}\to\Jac(F_7)$ is onto of generic degree $15!$. Indeed, in degree 15 Riemann--Roch gives $h^0(L)=1+h^0(K\otimes L^{-1})$, with the last term zero generically because $\deg(K\otimes L^{-1})=13$. Theta is $W_{14}$. Appendix F gives the details and a direct map $F_7^4\to A$. Pullback and pushforward divided by degree transfer Shioda's result to all powers of this Jacobian. For a quotient $q$ with fibre dimension $d$ and ample class $h$, apply the projection formula to $q^*\xi\,h^d$ and divide by the positive fibre degree. Therefore \emph{every rational Hodge class on every power of the CM limit $A$ is algebraic}. This argument is independent of the preprint on general abelian fourfolds.

\subsection{A formula for the two classes}
Choose $W_{\rm alg}\in\mathrm{CH}^2(A)_{\QQ}$ with class $W$. For $k=1,2,3$ set
\[
 \mathcal C_k=\sum_{a=\pm k,\ \epsilon=\pm1}
    \big((x,y)\mapsto\epsilon D^a x+y\big)^*W_{\rm alg}.
\]
Algebraic representatives of the marked odd parts are
\[
 \mathcal R_0=(-2\mathcal C_1+\mathcal C_2+\mathcal C_3)/4,\qquad
 \mathcal R_Y=(2\mathcal C_1+\mathcal C_2-3\mathcal C_3)/28 .
\]
Summation over signs removes odd first-copy degrees. Degrees zero and four cancel because the deck sums on the tetrahedra are zero and the coefficients sum to zero. On a weight $a$ in first-copy degree two the multiplier is $2(\zeta^{ka}+\zeta^{-ka})$. Substitution gives exactly the two polynomials of \S6.

\newpage
\section{Divisor corrections and a correspondence}
Write $e$ for projection to $E$ and $d=1-e$. Let $K$ act by $-g$ on $H_E$, by $g$ on $\overline H_E$ and by zero on the inner factor. In homology its elliptic matrix is $\left(\begin{smallmatrix}1&2\\-4&-1\end{smallmatrix}\right)$. Define two lists of endomorphisms, indexed from zero, using homology actions for the matrices,
\[
 \mathcal L=(e,d,d(D+D^{-1}),d(D^2+D^{-2})),\qquad
 \mathcal X=(e,K,d,dD,dD^2,dD^3,dD^4,dD^5).
\]
Use $L_i^{\rm div},R_i^{\rm div}$ for the two pullbacks of the divisor with alternating matrix $J\mathcal L_i$. These are algebraic by Rosati symmetry and Lefschetz $(1,1)$. Write $C_j^{\rm div}$ for the cross class with upper right block $J\mathcal X_j$ and negative transpose below, obtained by pulling back the polarization under $(x,y)\mapsto x+\mathcal X_j y$ and subtracting its pure terms.

For each of $Z_0,\Zy$ the file \file{divisors.json} gives the rational coefficients of 36 products. Keys of the form \file{L0 R1} and \file{C0 C4} denote $L_0^{\rm div}R_1^{\rm div}$ and $C_0^{\rm div}C_4^{\rm div}$ respectively. Call these two sums $\mathcal E_0,\mathcal E_Y$. The checker builds 16 pure products and 36 symmetric cross products. Their copy-degree tensor span has dimension 40. With cross blocks $a,b$ the product has matrix
\[
 \bigwedge^2 a+\bigwedge^2 b-\bigwedge^2(a+b).
\]
The minus sign comes from moving a one-form of the second copy across a one-form of the first. Solving in a pivot basis and multiplying back proves $\mathrm{cl}(\mathcal E_j)=Z_j-R_j$ on all 784 entries. Thus $\mathcal Z_j=\mathcal R_j+\mathcal E_j$ represents the full flat specialization.

\step{A single correspondence.} Let $W'_{\rm alg}$ be the pullback of $W_{\rm alg}$ by $K+d$. The forms $W,W'$ have intersection matrix $\diag(2,14)$, checked by exterior multiplication in the integral dual basis. In $\mathrm{CH}^4(A\times A^2)_{\QQ}$ take
\[
 \Gamma=\tfrac12 W_{\rm alg}\boxtimes\mathcal Z_0+
             \tfrac1{14}W'_{\rm alg}\boxtimes\mathcal Z_Y .
\]
Then $\Gamma_*W=Z_0$ and $\Gamma_*W'=\Zy$ by integration over $A$. This is an existence construction. Its input $W_{\rm alg}$ is supplied by \S9. Appendix E proves an obstruction to transporting its class when all three copies vary.

\boxtext{\textbf{Historical scales.} The identity $\spc(\Pi_-)=P_{\rm res}$ is false for a pure odd plane in the full cohomology group. In the period-one realization one has $o(\mathcal F)=\langle R_0,\Ry\rangle$. Comparing that image to an independently scaled historical plane still requires its scale dictionary. An agreement of formal graph matrices alone does not provide it.}
\newpage
\section{Audit of the certificate and its limits}
\step{Root disks.} Work in the parameter $d=t-1$. At a proposed centre $(u_0,d_0)$ expand $G_{1+d_0+h}(u_0+w)=\sum a_{ij}w^ih^j$. On each segment with $|h|\le H$ require
\[
 r\|a_{10}\|_\infty >
 \sum_{(i,j)\ne(1,0)}\|a_{ij}\|_1 r^iH^j .
\]
Here the two norms are on real and imaginary coordinates. The test implies the strict Rouch\'e bound against $a_{10}w$. All quantities in \file{transport.py} are scaled Gaussian integers. Segment radii are at most one sixteenth of the nearest centre distance in maximum norm. Separate endpoint disks of radius $2^{-35}$ are proved to lie within the matched disjoint disks. The centre chords and actual paths are homotopic by convex interpolation with shared endpoints of consecutive homotopies. Projected orders and rational crossing signs are checked exactly. No floating-point root finder participates in verification.

On $0\le s\le 2^{-8}$ the same test on the scaled inner polynomial and outer polynomial uses fixed radii $1/40$ in the respective coordinates. The seven inner disks contain the corresponding scaled endpoint disks and isolate the limiting heptagon. The signs of the coordinates and the ordering of the two upper-left real parts, and likewise below, identify the labels. The outer disks stay disjoint from the shrinking cluster. These tests certify the tail through the separating limit.

\step{Change of chart.} In \file{connector.py} the base root disks can be replaced by their centres throughout the sphere isotopy. The initial and final orders are certified, all nonreal disks avoid the real pole track, and the real finite $u$-root is greater than one. The omitted tenth point is $u=\infty$. After clearing positive denominators, projected differences have degree at most four. Bernstein subdivision proves a strict sign or isolates a single sign-changing zero with a strict height sign. Concurrent intervals are allowed only for disjoint exchanges. An early test requiring strict time separation even for commuting pairs was corrected. A deliberately reversed relative sheet sign passes the local order-seven test but fails the global zero-meridian check.

\step{How to reproduce.} In a fresh extraction, run \file{python3 anc/run.py} with assertions enabled, Python 3.12, SymPy 1.14 and NumPy 2.3.5. Compare the output with \file{anc/replay.log}. The frozen inputs include all centres, the archived words and the two manuscript witnesses. Source code, exact rational matrices and the transcript are supplied. The computation is separate from a proof-assistant formalization. The topological identifications, the fixed-part argument and the transfer from Fermat curves require mathematical review. The archive was replayed on 29 December 2026, with output identical to the retained replay transcript.

\step{AI disclosure.} Created with the help of my AI assistant. ChatGPT contributed substantially to the mathematical arguments, computations, and exposition. AI-assisted readers supplied critiques and separate computations. The revisions to the special-fibre transfer address a reported objection; the computation and review records do not constitute independent human peer review. The author takes responsibility for the manuscript. No claim of algebraicity at a smooth or generic fibre is made.

{\small
\textbf{Sources.} [1] T. Bouchet, J. Hanselman, A. Pieper and S. Schiavone, \href{https://arxiv.org/pdf/2510.00093}{\emph{Mumford-type Shimura Curves Contained in the Torelli Locus}}, (4.6), Lemma 4.9. \quad
[2] F. Charles and C. Schnell, \href{https://www.imo.universite-paris-saclay.fr/~francois.charles/AH.pdf}{\emph{Notes on Absolute Hodge Classes}}, Thm.~33. \quad
[3] T. Shioda, \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN235181684_0245/PPN235181684_0245.pdf\#page=182}{\emph{The Hodge Conjecture for Fermat Varieties}}, Math. Ann. 245 (1979), 175--184, Thm.~IV. See \file{anc/reproduction.json} for the conventions and computational provenance.
}

\newpage
\section*{Appendix A\quad Radial cuts and the second oval cycle}
This supplies the comparison to the radial convention used in the corrected Round 28 calculation and to the elliptic convention of Round 31. It also records which choices of the second cycle have actually been made.

On the quartic take $q=x_{\rm family}+2$ and $w=y_{\rm family}/q^3$ at $t=1$. On the elliptic component,
\[
 w^2=-q(q-2)(44q^2-225q+288)/64,\quad
 u=q/(q-2),\quad v=32w/(q-2)^2 .
\]
Writing $y_E^2=x_E^3-35x_E/16-49/32$, the real change of coordinates is
\[
 q=\frac{96}{4x_E+41},\qquad w=\frac{96\sqrt6\,y_E}{(4x_E+41)^2},\qquad
 \frac{du}{2v}=-\frac1{16}\frac{dq}{2w}=\frac{\sqrt6}{24}\frac{dx_E}{2y_E}.
\]
The oval from $q=0$ to $2$ with $w>0$, returning on the other sheet, therefore maps to $\lambda$ and has negative real period for $dx_E/(2y_E)$. Let $\lambda_E$ have positive real period $\Omega$ and $\eta_E$ period $(1+g)\Omega/2$. Since $H_E(\eta)/H_E(\lambda)=(1-g)/2$,
\[
 \lambda_E=-\lambda,\qquad \eta_E=\eta-\lambda .
\]
On $y_D^2=X^7-3$ take $Z=-24i\sqrt2\,y_D$. The outward radial lift $R$ now has $y_D>0$ on the positive real ray from $r$ to infinity. The six radial cuts $D_*^jR$, $0\le j\le5$, have alternating Gram matrix with first row $(0,1,-1,1,-1,1)$ and constant diagonals. Its determinant is one.

With these two elliptic cycles followed by the six radial cuts, the matrix from the original $x$-chain is
\[
 \begin{pmatrix}
 0&0&0&0&0&1&-1&-1\\0&0&0&0&0&0&1&0\\
 1&0&0&0&0&0&0&0\\0&1&0&0&0&0&0&0\\
 -1&2&0&0&1&-1&0&0\\-1&2&0&-1&1&0&0&0\\
 -1&1&1&0&0&0&0&0\\-1&0&1&1&0&0&0&0
 \end{pmatrix}.
\]
Fix the common lift sign by the positive-$w$ oval. The actual integral pair $v_8,\ v_8-v_7$ then specializes to $-\lambda_E,-\eta_E$. In particular the second vector is represented by a difference of two lifted arcs and pairs to $+1$ with the first in that order. In the auxiliary rational convention $\spc(\mathrm{oval}^*)=\beta\lambda_E-\eta_E/2$, taking $(v_8-v_7)/2$ gives $\beta=0$. Adding a multiple of $v_8$ would change that value. A half-integral column describes a chosen rational frame. The compact-type integral specialization has no factor of two. The original unspecified dual cannot be uniquely reconstructed from a pairing alone.

\newpage
\section*{Appendix B\quad A local proof of the seventh arc}
This proof separates the local sheet choice from the global calculation of the braids. The latter places the starting chain in the required projected order. For the local argument take $0<s\le 1/256$ and put $\rho=1/40$. There is \emph{no positive outer branch root}. The two nonzero roots of the outer cubic are
\[
 b_\pm=\frac92\ \pm\ \frac{3i}{2\sqrt7}.
\]
Write $\alpha_s$ for the unique real finite root in the $u$ chart and $b_s$ for the outer root near $b_+$. The exact root in the smooth fibre is $\alpha_s$, with $\alpha_s/s^2\to r$.

\step{Uniform separation.} Write $A(u,d)=G_{1+d}(u)$ and $B(X,s)=s^{-14}A(s^2X,s^7)$. On $|X-r\zeta^j|=\rho$ the term $B(X,0)$ has absolute value greater than 480. Indeed with $l=1169/1000<r<h=117/100$ a lower bound is
\[
 1152\left(7l^6\rho-\sum_{k=2}^7\binom7k h^{7-k}\rho^k\right).
\]
On these disks the sum of absolute bounds for the remaining terms is less than 40, by substituting $(h+\rho,1/256)$ into the positive-coefficient majorant of $B(X,s)-B(X,0)$. On the outer circles $|u-b_\pm|=\rho$ the main term has absolute value at least $56(9/2-\rho)^7\rho(1-\rho)>40000$. The remaining terms have absolute sum less than $10^{-6}$ using $(5,2^{-56})$. These inequalities are rational and are checked in \file{local.py}. Rouch\'e and complex conjugation give seven inner roots and two outer roots with exactly one real root.

The roots of $x^3+x^2-2x-1$ are $2\cos(2\pi j/7)$ for $j=1,2,3$ in decreasing order. Brackets $(1.24,1.25),(-0.45,-0.44),(-1.81,-1.80)$ and the positive sines give the stated inner order in \S2. The projected centres differ by more than $0.95$ in the $X$ chart. The two disk errors total at most $12\rho=0.30$. Thus the real root is the seventh and $b_s$ the eighth. In particular $\alpha_s<s$.

\step{Choose the path before choosing the lift.} Replace the chord $[\alpha_s,b_s]$ by $[\alpha_s,s]\cup[s,b_s]$. The intervening triangle lies in the closed strip between two consecutive projected roots. Its only branch points are the two endpoints. Linear interpolation of the bend gives an isotopy relative to them. Since the real polynomial has one real root and negative leading coefficient, $tG_t(u)<0$ for every real $u>\alpha_s$. Choose $Y=-i\sqrt{-tG_t(u)}$ on the real segment. The two ordinates $Y/s^7$ and $Y/u^3$ then have exactly the same negative imaginary sign. This argument uses the smooth polynomial on the whole segment.

\newpage
\section*{Appendix B continued\quad Orientation through the node}
On the inner component the segment runs from $\alpha_s/s^2$ to $1/s$. On compact subsets away from the endpoints it approaches the outward radial segment on the specified sheet. The subsequent upper segment has $\Re u\ge s$ and consequently leaves every compact subset of the inner chart. In the outer chart it tends to the segment from zero to $b_+$.

To check the sheet when turning up toward $b_s$, fix a small positive $\delta$. In the sector $\Re u\ge s$, $|u|<\delta$, $0\le\arg u\le\pi/4$ there are no branch points for small $s$. Here is a direct way to control continuation. Replace the first part of the turn by the positive real segment to $|u|=\delta$, followed by a circular arc to the original upper segment. The relevant sector is simply connected. The altered lift has the same continuation on its common endpoint. On the real part the sign of $v$ is known. On the fixed circle and along the remaining segment, the equations converge to the outer equation with simple endpoints. Ordinary continuation, using a square-root coordinate at $b_s$, gives precisely the branch reached from above the positive axis. One may take the limit at fixed $\delta$, then shrink $\delta$.

\step{Two intersections determine the elliptic class.} At $u=0$ take a coordinate $\xi$ with $u=\xi^2$, $v=-i\sqrt{1152}\,\xi(1+O(\xi^2))$. For $\theta=\arg b_+$ the outgoing directions of $\gamma,b,\lambda$ are respectively $1,e^{i\theta/2},i$. The last choice makes the negative-axis period positive imaginary after normalization on $\gamma$. Thus
\[
 \gamma\cdot b=b\cdot\lambda=1,\qquad
 (\gamma\cdot\lambda)_0=1 .
\]
At infinity take $u=\xi^{-2}$ and $v=-i\sqrt{56}\,\xi^{-3}(1+O(\xi^2))$. The arriving directions of $\gamma$ and $\lambda$ are $-1$ and $-i$, giving the second $+1$. There are no other intersections, so $\gamma\cdot\lambda=2$ and $b=(\gamma+\lambda)/2=\eta$.

\boxtext{\textbf{Conclusion.} In the normalization of the nodal fibre the separating circle caps off on each side. Both outgoing segments have the stated orientations, and the return uses the opposite sheet in reverse order. Thus the seventh lifted arc has class $R+\eta$. The calculation fixes their relative sign.}

The control reversing just one component checks consistency with a \emph{fixed} matrix $L_0$. Because that matrix was itself obtained by transport, the control alone could not choose the geometric sign. The local argument supplies it. A common sheet reversal changes all eight signs simultaneously and acts trivially on the exterior square.

\newpage
\section*{Appendix C\quad Pairing and finite-orbit checks}
\step{Which side carries the transpose?} For a homology matrix $L$ with $L^tJL=J$ the ordinary dual cohomology action is $a=L^{-t}$. Inverting the symplectic identity gives $a^tCa=C$ with $C=-J^{-1}$. Taking second exterior powers yields
\[
 g^tGg=G,\qquad gG^{-1}g^t=G^{-1},\qquad
 (gTg^t)G=g(TG)g^{-1}.
\]
In particular the tensor pairing in \S7 is invariant, by cyclicity of trace. The reversed expression $gGg^t=G$ in the offline review fails in this basis. On the first exterior pair $(0,1)$ one has $G_{00}=1$ and $(g_0Gg_0^t)_{00}=36$. For $g_0,g_1,g_\infty$ the ranks of $gGg^t-G$ are respectively $20,18,28$. The original tensor calculations use the valid conjugation law.

\step{A second upper bound without a cyclic vector.} Put $a_M=\bigwedge^2 M^{-t}$ for $M=H,H'$ as in \S4. Directly stack the equations for the tensor entries. This gives the integer matrix
\[
 \mathcal M=
 \begin{pmatrix} a_H\otimes a_H-I_{784}\\a_{H'}\otimes a_{H'}-I_{784}\end{pmatrix}
 \quad\text{of size }1568\times784 .
\]
The ranks in both $\mathbb F_{29}$ and $\mathbb F_{101}$ are 780. Either rank is a rational lower bound. The four independent rational tensors fixed by the full monodromy give the other bound. This supplies a second proof of the four-dimensional upper bound without reducing the cyclic relations of \S4. The script \file{crosscheck.py} starts from the printed $L_0$ and a cyclic shift for $D_*$. It reads the saved lifts only for the further rational checks.

\step{Why the projection formula follows.} The Gram on the full fixed space is nondegenerate, as verified by exact calculation. The generic divisor part is even and orthogonal to $\mathcal F$. For $Z,Z'\in\mathcal F$,
\[
 \langle o(Z),Z'\rangle
 =\langle o(Z),o(Z')\rangle=\tfrac13\langle Z,Z'\rangle .
\]
The pairing against the two remaining fixed directions vanishes as well. Thus the projection of $o(Z)$ is $Z/3$ on the entire fixed space.

\step{Evidence boundary.} The first offline reader performed no executions. We replayed version 1 separately, checked all 27 archived hashes before and after execution, and compared the complete log byte for byte. The added scripts use new calculations on the same geometric family. They are same-project checks. The geometric arguments remain subject to specialist review.

\newpage
\section*{Appendix D\quad Five cycles detect every odd class}
Noncommutation with parity alone would allow an invariant odd line. Here is a more precise result that uses only the printed $L_0$ and the period-one frame. For $d=4,5$ let $q_d$ evaluate a cohomology class on $c_0,\ldots,c_{d-1}$. Put $S_d=q_dL_0^{-t}$. On the 12-dimensional odd CM Hodge subspace $\mathcal O$ define
\[
 \mathcal D_d(T)=(\textstyle\bigwedge^2 S_d)\,T\,(\textstyle\bigwedge^2 S_d)^t.
\]
The output is measured entirely on the genus-three factor. It belongs to the even part. All measurements use the same $q_d$ on both copies.

\boxtext{\textbf{Proposition.} The map $\mathcal D_5$ is injective. For $\mathcal D_4$ the kernel over $\QQ(\zeta)$ is the single line generated by $\pi_{2,2}m^*(U+V')$. No common four-dimensional linear measurement on $H^1$ can detect the entire odd space this way.}

\subsection{The two small determinants}
Work over $\QQ(\zeta)$. Let $X_-$ have ordered basis $(e_1,e_2,e_3,e_5)$ and $X_+$ ordered basis $(e_0,e_4,e_6,e_7)$. They are complementary four-spaces. In each, the six tensors $e_I\otimes e_{I^c}$ for $|I|=2$ give exactly its six odd slots. In the integral dual basis the first four measured rows of $L_0^{-t}$ are
\[
 \begin{pmatrix}
 1&0&-1&0&-1&0&0&-1\\
 0&0&0&0&0&0&1&0\\
 0&0&0&0&0&-1&-1&0\\
 0&0&0&1&1&0&0&0
 \end{pmatrix}.
\]
Their determinants after restriction to $X_-,X_+$ are $-2,+2$ respectively. To check by hand, expand in the elliptic column. The first factor is $(1\mp g/7)/2$ in the displayed order of the spaces. The other three columns, for $w=\zeta^j$, are
\[
 (w^4,-w^3-w^4,w+w^2)^t,\qquad
 j\in(1,2,4)\ \text{or}\ (3,5,6).
\]
In either triple the product of the $w$'s is one. Factoring out $w$ from each column, adding the first row to the second, and reversing the rows gives the determinant with rows $1+w,w^2,w^3$. It is the Vandermonde product times $e_2(w)+e_3(w)$, using elementary symmetric functions here. By expansion and $g=\zeta+\zeta^2+\zeta^4-\zeta^3-\zeta^5-\zeta^6$, both Vandermonde products equal $-g$, and the last factors are $(1-g)/2,(1+g)/2$. Multiplication proves the two values.

\newpage
\section*{Appendix D continued\quad Injectivity and sharpness}
Put $Y_\pm=S_5X_\pm$. Each has dimension four by the two determinants. Their sum has dimension five because $S_5$ is onto, so $K=Y_-\cap Y_+$ has dimension three.

Suppose that the images from the two sets of six slots cancel. Each common image lies in
\[
 \big((\textstyle\bigwedge^2Y_-)^{\otimes2}\big)\cap
 \big((\textstyle\bigwedge^2Y_+)^{\otimes2}\big)
 =(\textstyle\bigwedge^2K)^{\otimes2}.
\]
To see the equality, extend a basis of $K$ by one new vector for each $Y_\pm$ and inspect the simple wedge tensors of that basis. Now write the common image using the four transported vectors $f_i$ of either one of the spaces,
\[
 \sum_{|I|=2} b_I f_I\otimes f_{I^c}.
\]
The $f_I$ are a basis of its second wedge. Contracting with dual basis vectors in the two slots shows that each nonzero $b_I$ would force \emph{both} $f_I$ and $f_{I^c}$ into $\bigwedge^2 K$. A nonzero simple bivector in $\bigwedge^2 K$ has its two-plane in $K$, as is seen by contraction with linear functionals. All four independent vectors would lie in a three-space. This is impossible. The images therefore have zero intersection and each set of six remains independent. This proves injectivity.

\subsection{Why four cannot suffice}
For any common map to a four-space the two signed shuffle tensors of $U,V'$ land in the image of its fourth wedge under the $(2,2)$ shuffle. This image has dimension at most one, so there is always a kernel vector. For the displayed $S_4$ the two determinants give the cancellation on $U+V'$. The rank modulo 29 at $\zeta\mapsto16$ is 11 on the twelve slots. Since all entries are integral at that prime and 16 has order seven, the rank over $\QQ(\zeta)$ is exactly 11. The lost rational line is the line of the shuffle of $W'$ from \S10, since $W'=g(U+V')/7$.

\step{Consequences.} Before transport every element of $\mathcal O$ evaluates to zero on genus-three cycles alone. After the zero meridian the five-cycle measurement detects every nonzero one. The infinity meridian has the same action on this subspace because $g_\infty=g_0^{-1}g_1^{-1}$, $g_0^2=I$, and $g_1$ fixes all twelve slots. This proves the even-component rank assertion in \S7 without drawing any inference merely from noncommutation. It also explains why the restriction of ambient monodromy to these twelve coordinates cannot be treated as a representation there.

\newpage
\section*{Appendix E\quad An obstruction to moving the correspondence}
Let $\mathcal V_t=H^4(A_t,\QQ)$ and $\theta$ denote the principal polarization. Continue the markings to the compact-type point. Write
\[
 \mathcal I=\langle Z_0,\Zy,G^{-1},pp^t\rangle,\qquad
 P_{\mathcal I}:\mathcal T\longrightarrow\mathcal I
\]
for the fixed space and the orthogonal projection of Appendix C. Both the pairing and this projection are monodromy invariant. The projection exists because the Gram matrix on $\mathcal I$ is nonsingular.

\boxtext{\textbf{Proposition.} If $C:\mathcal V\to\mathcal T$ is a rational map with finite orbit under simultaneous transport, then
\[
 P_{\mathcal I}C(v)=\frac{\int_A v\smile\theta^2}{24}\,P_{\mathcal I}C(\theta^2).
\]
In particular $P_{\mathcal I}C$ vanishes on the entire plane $\langle W,W'\rangle$. This also holds after projecting further to $\mathcal F$.}

\step{Source calculation.} The finite-orbit space of $\mathcal V$ is $\QQ\theta^2$. Indeed let $j=\pi_{2,2}m^*$ and $\Delta$ be the diagonal. For any simple fourfold wedge the six shuffles in $j$ become the original wedge with positive sign after diagonal pullback. Thus $\Delta^*j=6\,\mathrm{id}$. Both maps commute with transport. If $v$ has finite orbit, $j(v)$ belongs to $\mathcal I$. Exterior multiplication gives
\[
 \Delta^*(Z_0,\Zy,G^{-1},pp^t)=(0,0,-2\theta^2,\theta^2).
\]
Hence $v$ is a multiple of $\theta^2$, which is fixed. Independently, the two congruence words give the stacked equations
\[
 \begin{pmatrix}\bigwedge^4 H^{-t}-I_{70}\\
 \bigwedge^4 (H')^{-t}-I_{70}\end{pmatrix}
\]
of rank 69 modulo 29 and 101. By \S4 this gives the same bound. The file \file{source\_obstruction.py} checks the ranks and recovers both forms from the period-one columns.

\step{Proof of the proposition.} For fixed $Y\in\mathcal I$, the functional $v\mapsto\langle C(v),Y\rangle$ has finite orbit. Poincar\'e duality identifies it with a finite-orbit class of $\mathcal V$. It is therefore proportional to $v\mapsto\int_A v\smile\theta^2$. Evaluate at $\theta^2$ and use $\int_A\theta^4=24$. Nondegeneracy on $\mathcal I$ gives the formula. At the limit, $\theta^2$ is even and $W,W'$ are odd, so the two integrals vanish. \hfill$\square$

\newpage
\section*{Appendix E continued\quad Two points already suffice}
\boxtext{\textbf{Two-point assertion.} Fix a rational Hodge correspondence at the order-seven fibre, with cohomological action $C$ from $\mathcal V$ to $\mathcal T$ after projection to the indicated copy degrees. If $P_{\mathcal I}C$ is nonzero on $\langle W,W'\rangle$, its class cannot be Hodge after parallel transport to \emph{any} $A_t^3$ with $C_{7,t}$ smooth, including $t=2$, along any path. Here all three copies of the abelian fourfold vary together.}

\step{The geometric input.} Use [1, \S2.1, Prop.~4.14 and Thm.~4.15]. The extended family is a Mumford-type Shimura family. In a parallel frame on the uniformizing half-plane, the Hodge circles on $H^1$ are the images of the point stabilizer circles in the same $\mathrm{SL}_2(\mathbb R)$ factor. The two compact factors of the datum are trivial on the circle. Dualization and taking tensor powers give the same description on all cohomology of all powers. Finite central inertia does not change the Lie algebra.

The two marked periods must be distinct. Equal periods would give isomorphic integral polarized weight-one Hodge structures and hence isomorphic principally polarized complex tori. The limit is a nontrivial product with product polarization. Its theta divisor is reducible, by taking the product of the two theta sections. A smooth connected genus-four Jacobian has irreducible theta divisor, a translate of the image of its third symmetric power. Thus no choice of parallel marking identifies these periods.

\step{Two circles.} Move the two points simultaneously to $i$ and $qi$ with $q>0$, $q\ne1$, by sending their geodesic to the imaginary axis. The two infinitesimal generators can then be taken to be
\[
 B=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 A_q=\begin{pmatrix}0&q\\-1/q&0\end{pmatrix}.
\]
In coordinates $(a,b,c)$ on $\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)$, the determinant of $B,A_q,[B,A_q]$ is $(q-q^{-1})^2$. They span $\mathfrak{sl}_2(\mathbb R)$.

A class of middle Hodge type at both points is annihilated by both generators, hence by their bracket and the entire Lie algebra. It is fixed by every Hodge circle of the disk. For a rational class, the polarization and denominator argument of \S5 on $A_t^3$ then gives finite monodromy orbit. Passing to the induced map $C$ preserves finiteness. The proposition contradicts the stated nonvanishing. \hfill$\square$

\newpage
\section*{Appendix E continued\quad Consequences and limits}
\step{The correspondence in \S10.} Its action has $P_{\mathcal I}\Gamma_* W=Z_0$ and $P_{\mathcal I}\Gamma_* W'=\Zy$. Consequently the parallel class of $\Gamma$ ceases to be Hodge at every smooth parameter. Any alternative special-fibre correspondence retaining even one nonzero projected value on that plane has the same obstruction. A finite base change can alter the paths but cannot remove it. This rules out the proposed deformation even if no equations for its support are prescribed.

\step{A common generalization.} For any tensor construction on the moving $H^1$, a rational flat tensor of type $(p,p)$ at two distinct marked periods has that type throughout the disk. Indeed the two-circle argument used no particular exterior degree. In particular a nonzero pure odd class in the twelve-dimensional space of \S7 cannot be transported to a rational Hodge class at any smooth fibre. The same holds for every nonzero combination of $W,W'$ by the source computation. By contrast, $Z_0$ and $\Zy$ are Hodge throughout.

\step{A test for other proposed correspondences.} At the special point, let $C$ be the action of a codimension-four correspondence from $A$ to $A^2$. The two pairings
\[
   \langle C(v),Z_0\rangle,\quad\langle C(v),\Zy\rangle,
   \qquad v=W,\ W',
\]
give four tests. A single nonzero value rules out parallel transport as a Hodge correspondence to any smooth parameter. Vanishing gives only a necessary condition. For the displayed $\Gamma$ the two rows of values give the nonsingular Gram matrix of \S7. The obstruction comes from the moving input, even though the prescribed outputs are themselves fixed.

\step{Infinitesimal version.} In the upper half-plane coordinate the failure is already first order. For a real class $v$ of type $(p,p)$ the derivative of the Hodge condition is the lowering operator of the split $\mathfrak{sl}_2$ applied to $v$. Indeed, trivialize the varying filtration by a local complex group element. Differentiating its inverse on $v$ modulo $F^p$ leaves just its $(-1,1)$ component, which spans this tangent line. If this kills $v$, its complex conjugate does too. Their bracket and the two operators then kill $v$, forcing $v$ to be Hodge everywhere. This argument concerns the uniformizing coordinate. A ramified reparametrization can raise the vanishing order.

\subsection{What remains available}
If the source is kept constant at $A$ and only the target varies, the preceding proposition does not apply. In that setting, at a given parameter, existence of a rational algebraic correspondence realizing both prescriptions is \emph{equivalent} to algebraicity of the two target classes. In one direction apply it to the algebraic inputs of \S\S9--10. Conversely, given the two target cycles, use the same external-product formula as in \S10, with the fixed dual input cycles. This equivalence alone gives no new way to produce the target cycles.

\boxtext{\textbf{Boundary.} The obstruction concerns parallel transport of a particular kind of correspondence. It says nothing adverse about an independently constructed cycle on the smooth square or about constructions using different auxiliary varieties. It cannot decide their existence.}

\newpage
\section*{Appendix F\quad The Abel sum and the second report}
The second report challenged the transfer in \S9 on the ground that the image with 15 ordered points is a theta divisor. This puts the theta divisor one degree too high. The following proof also explains the difference between a finite morphism and one of finite generic degree.

\step{The full Jacobian.} On a smooth complex curve $C$ of genus $g\ge 2$ let $W_d$ be the effective locus in $\mathrm{Pic}^d(C)$. Identify that torsor with the Jacobian by a base point. For any $L$ of degree $g$, Riemann--Roch gives
\[
 h^0(L)=1+h^0(K_C\otimes L^{-1})\ge 1 .
\]
Thus $W_g=\mathrm{Pic}^g(C)$. The locus with $h^0(L)>1$ is the image under $M\mapsto K_C\otimes M^{-1}$ of $W_{g-2}$, of dimension at most $g-2$. A general $L$ therefore has exactly one effective divisor. Its points are distinct, since the image of the repeated-point locus in the symmetric power has dimension at most $g-1$. The unordered Abel map is birational and its ordered version is generically finite of degree $g!$. The theta divisor is $W_{g-1}$ up to translation. See J. S. Milne, \href{https://www.jmilne.org/math/xnotes/JVs.pdf}{\emph{Jacobian Varieties}}, Thm.~5.1(a), Cor.~5.5 and \S6.

For the smooth plane septic, $g=(7-1)(7-2)/2=15$. In particular $W_{14}$ is theta and $W_{15}$ is the full Jacobian. A general fibre of the ordered map contains $15!$ points. A special linear system of positive dimension produces a positive-dimensional fibre, so global finiteness would be too strong.

\step{The transfer and its scope.} For a proper generically finite surjection $f:X\to Y$ of degree $n$ between smooth connected projective varieties,
\[
 f_*f^*\xi=\xi\smile f_*1=n\xi .
\]
Hence an algebraic representative of $f^*\xi$ gives one for $\xi$ by proper pushforward and division by $n$. For the product map $f^k$ one divides by $n^k$. Applying [3, Thm.~IV] to $F_7^{15k}$ proves the result for $\Jac(F_7)^k$. The quotient argument of \S9 then finishes the transfer. Shioda also gives a corollary following Theorem IV on p.~182 covering products of Jacobians of curves dominated by a Fermat curve under his arithmetic condition. The proof here needs only the product theorem.

\boxtext{\textbf{Disposition.} The original implication in \S9 holds. The second reader's computations from the printed data are distinct from an execution of the archive. We record them as reported checks. The first reader reported no execution. The replay in this version is our own.}

\newpage
\section*{Appendix F continued\quad A map from four Fermat curves}
Here is a second proof of the special-fibre assertion. It avoids the genus-15 Jacobian and the CM isogeny calculation. Use $D_1,D_2$ of \S9, writing $(a,w)$ for their affine coordinates. Both projections $F_7\to D_b$ have degree seven. Generically, one can choose any seventh root $y$ of $1-a$ and then $x=w/y^b$ is forced.

\step{Elliptic quotient.} On $D_2$ set
\[
 r_0=w,\qquad r_1=\frac{w^2}{1-a},\qquad r_2=-\frac{w^4}{a(1-a)},\qquad
 S=\sum_{i<j} r_ir_j,\qquad T=\sum_i r_i .
\]
Using $w^7=a(1-a)^2$ gives
\[
 T^2+3ST-T+S^3-2S+3=0 .
\]
Consequently the following coordinates satisfy the equation of the outer component in \S1,
\[
 u=\frac{12}{7}(S+1),\qquad v=\frac{24\sqrt6}{7}(2T+3S-1).
\]
The map extends to the smooth projective curves. The only possible poles of the $r_i$ are the three points over $0,1,\infty$. At these points their respective order triples are $(1,2,-3),(2,-3,1),(-3,1,2)$. In every case the minimum pair sum is uniquely $-2$. Thus $u$ has pole degree six. Its pole degree on $E$ is two, so the map $D_2\to E$ has degree three. All polynomial identities and the orders are checked in \file{fermat.py}.

\step{The other three factors.} The identification $D_1\to D$ is
\[
 X=12^{1/7}w,\qquad Z=\sqrt{3456}\,(2a-1).
\]
Use the first Fermat factor for $F_7\to D_2\to E$. On the other three factors use $F_7^3\to D_1^3\to J_D$, with the last map the ordered Abel sum translated by three times the point at infinity. This last map has generic degree $3!$. Together these maps give
\[
 f:F_7^4\longrightarrow E\times J_D=A,\qquad
 \deg(f)=(7\cdot3)\,7^3\,3!=43{,}218 .
\]
Thus [3, Thm.~IV] on $F_7^{4k}$ and pushforward divided by $43{,}218^k$ suffice on $A^k$. For the input $W$ alone only $F_7^4$ is needed. This specifies the map used for transfer. The existence of a cycle representing $f^*W$ still uses Shioda's theorem.

\end{document}